\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\Z}{\mathbf Z_p}
\newcommand{\F}{\mathbf F_p}
\newcommand{\reg}[2]{#1[\![#2]\!]}
\newcommand{\cl}[1]{\overline{\langle #1\rangle}}
\DeclareMathOperator{\aug}{aug}
\DeclareMathOperator{\Hom}{Hom}
\title{A rank-two obstruction to realizing coarse extensions\\with completed regular coefficients}
\author{An Ju}
\date{31 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We study a continuous version of Drinfeld's coarse extension category. For an
abelian pro-$p$ group $G$ and a nonzero profinite abelian pro-$p$ coefficient
group $M$, use the completed regular module $\reg{M}{G}$ with coset-sum
transition maps. If $M$ contains an element of order $p$, every coarse
object is realizable if and only if no open subgroup of $G$ has generator
rank two. In the positive case every object is split. For $G=\Z^d$
we remove the restriction on $M$: a nonrealizable object exists precisely
when $d=2$ and $M[p]\ne0$. In particular changing the regular coefficients
from $\F$ to $\Z$ restores realizability in dimension two. The proof uses
canonical fixed points of affine fibres, a modification of one subgroup
law, and an integral commutator construction. It does not require a
choice of compatible realizations on finite quotients.
\end{abstract}

\section{The two criteria}

Fix a prime $p$. Throughout, $G$ is an abelian pro-$p$ group, not
necessarily finitely generated, and $M$ a nonzero profinite abelian
pro-$p$ group. Put
\[
 A=\reg{M}{G}=\varprojlim_{N\leq_o G} M[G/N],
 \qquad d(U)=\dim_{\F}\Hom_{\rm cont}(U,\F),
\]
where $\leq_o$ means open subgroup. The finite arrays $M[G/N]$
have the left translation action, and a transition adds the entries
over each coset. The entries themselves can be infinite profinite groups.
Throughout, $M$ has trivial action before forming the regular module.
The notation $M[p]$ means the kernel of multiplication by $p$.

\begin{theorem}\label{main}
If no open subgroup $U$ of $G$ has $d(U)=2$, every continuous coarse
object for $(G,A)$ is split. If $M[p]\ne0$, the converse holds in
the stronger form: whenever there is such a $U$, some continuous coarse
object has no realization by any profinite extension.
\end{theorem}

\begin{theorem}\label{free}
For $G=\Z^d$, $0\le d<\infty$, all continuous coarse objects for
$(G,A)$ are realizable if and only if $d\ne2$ or $M[p]=0$.
For $d=2$ and $M[p]=0$ the realizable objects need not be split.
\end{theorem}

These are assertions about a \emph{fixed} coefficient module.
For example a missing object exists for $\reg{\F}{\Z^2}$, but none
exists for $\reg{\F}{\Z^3}$ or for $\reg{\Z}{\Z^2}$. The restored
realizability in dimension three is not monotonicity under passing
to closed subgroups: the rank-two subgroup is not open.
For finite noncyclic abelian $p$-groups one always encounters an
open subgroup of rank two, for instance a copy of $C_p^2$.

Our starting point is Drinfeld's discrete category
\cite[Appendix C, especially C.2.2--C.2.5]{D}. His Proposition C.2.3
assumes finite action image; parts (a) and (b) distinguish morphisms
between genuine objects from existence of a realizing extension.
Here the action is faithful and usually infinite. We specify the
continuous category directly. We do not assume the coarse object is given
by genuine finite extensions. The problem is not the vanishing of ordinary
second cohomology: in the negative construction every individual central
law is abstractly split. No arithmetic origin of such data is asserted.

The mechanisms behind the two thresholds are different. In high rank
one can pass to arbitrarily small open subgroups still containing a
given pair of elements. On a plane this need not be possible. Instead,
after removing a genuine commutator, taking $p^n$-th powers multiplies
a product defect by $p^n$, while projecting it from the corresponding
open subgroup multiplies by $p^{2n}$. Comparing these operations is
effective over $\Z$ but not over $\F$.

\section{Data, quotients and fixed points}

Write the base and kernels additively, but use $g$ for the corresponding
translation operator. For a closed subgroup $U$ put
\[
 D_U=\overline{\sum_{u\in U}(u-1)A},\qquad A_U=A/D_U.
\]
A coarse object consists of a compact Hausdorff space $S$ continuously
mapping onto $G$, with the following continuous operations.
\begin{itemize}
\item The action of $A$ on the fibre $S_g$ makes it a torsor for
$A/(g-1)A$. There is a $G$-action (called conjugation) over the
trivial action on $G$, affine with the given action on $A$.
\item Positive powers $P_n:S_g\to S_{ng}$ form a multiplicative
monoid action, commute with conjugation and have linear parts
$1+g+\cdots+g^{n-1}$.
\item For each open $U$, the space $S(U)=S|_U/D_U$ is equipped with
a profinite central extension law over $U$ by $A_U$, inducing the
specified translations. Conjugation by $U$ and the powers on this
quotient are the genuine operations for that law. All maps for
inclusions of open subgroups, also after external conjugation by
$G$, are homomorphisms.
\end{itemize}
Isomorphisms are homeomorphisms over $G$ preserving all these operations.
A genuine profinite extension inducing the specified action on $A$
gives $S$ by taking $A$-conjugacy orbits; over $U$ its law is the
extension restricted to $U$ and divided by $D_U$. Realizability means
isomorphism to data so obtained. Split means isomorphism to the data
of the semidirect product.

We record some elementary details to avoid implicit discreteness
assumptions. For every closed $C\le G$,
\[
 A_C=\reg{M}{G/C},\qquad D_C=\bigcap_{U\ge C,\ U\ {\rm open}}D_U.
\]
Indeed in each finite array the difference subgroup is the kernel
of orbit summation, by transporting entries to one representative
per orbit. Use $U=C+N$ at level $G/N$ and pass to the limit by
compactness. Equivalently, to lift a compatible tuple impose its
finite projection conditions, which are closed and solvable on
every common refinement. If $C=\cl{g}$, then $D_C=(g-1)A$
because the latter is compact and contains all differences by integral
powers, hence by their limits. Thus $S|_C/D_C$ is the inverse limit of
the laws $S(U)|_C$ over open $U\ge C$: the intersection identity separates
the orbits, and compatible representatives exist by compactness.
In particular $g$ acts trivially on $S_g$, since it does so over $g$
in the central law for $\cl{g}$. The identity fibre has its canonical
origin. All projections from $S$ and identifications by compact
quotients used below carry their quotient topologies.

On any open $U$ suppose points $s_g\in S_g$ have been chosen for
$g\in U$. Their product defect in $S(U)$ is the unique
$\delta_U(g,h)\in M[G/U]$ such that
\[
 \bar s_g\bar s_h=\delta_U(g,h)+\bar s_{g+h}.
\]
If the points are $G$-fixed, the defect is a constant vector by external
conjugation. For $W\le_o U$ and $g,h\in W$, the defect at $U$ is the
coset sum of the defect at $W$. In particular a constant vector projects
by multiplication by $[U:W]$. A continuous choice of fixed points
preserved by powers and with zero defects gives a splitting of the
coarse object. Indeed $(b,g)\mapsto b+s_g$ factors through the compact
split coarse quotient, bijectively by the torsor property.

\begin{lemma}\label{affine}
Let $Q$ be abelian pro-$p$ with $d(V)\ge2$ for every open $V$.
Every continuous affine $Q$-torsor with coefficient $\reg{M}{Q}$
and regular linear action has a unique fixed point.
\end{lemma}
\begin{proof}
More generally, if $Q$ is infinite, $\reg{M}{Q}^Q=0$. For each finite
quotient $M_0$ of exponent $p^r$ and open $V$, refine $V$ by an open
$W$ of index divisible by $p^r$. Invariant vectors at $W$ are constant
and project to zero at $V$. These projections separate points.

For existence choose a point and let $b$ be its crossed homomorphism,
so $b(v+w)=b(v)+v b(w)$. Fix $M_0,V$ as above and denote the
projection to $M_0[Q/V]$ by $b_V$. Choose a chain of $r$ steps starting
at $V$, each taking the common kernel of two independent characters
on the current subgroup. Its final term $W$ has
$[V:W]=p^{2r}$ and $p^r V\subset W$. For $v\in V$,
\[
 b_V(v)_{V}=\sum_{t\in V/W} b_W(v)_t
           =b_W([V:W]v)_{W}=0.
\]
Indeed translation by $v$ has cycles of length $\ell=\operatorname{ord}(v+W)$
on $V/W$. Each cycle sum equals the value of $b_W(\ell v)$ at its
start. This is independent of the start: for $w\in W$ the crossed
identity in both orders gives $q b_W(w)=b_W(w)$ for every $q$,
since $w$ acts trivially. The restriction to $W$ is additive, giving
the middle equality after adding cycles. The last equality follows
from $p^{2r}v\in p^rW$.
Similarly $b_V(v)$ is constant for $v\in V$, hence zero.

Thus $b_V$ factors through $Q/V$ and is a coboundary on its regular
module. Explicitly for a crossed map $c$ on a finite abelian group written
additively, put $a_t=c(t)_t$; then $c(q)_t=a_t-a_{t-q}$.
At each finite level we therefore have a fixed point, and the closed
conditions of being fixed at each level have the finite intersection
property by common refinement. Compactness proves existence.
\end{proof}

\section{Splitting away from rank two}

\begin{proposition}\label{large}
If $d(U)\ge3$ for every open $U\le G$, every coarse object is split.
\end{proposition}
\begin{proof}
For each $g$ the action on $S_g$ factors through $Q=G/\cl{g}$ and the
coefficient group is $\reg{M}{Q}$. Every open subgroup of $Q$ has at
least two independent characters: on its preimage, vanishing at $g$
imposes at most one linear condition. Lemma~\ref{affine} gives a unique
fixed point $s_g$. The section is continuous, since the closed fixed
locus in $S$ is compact and projects bijectively onto $G$. Powers
preserve these points by uniqueness.

Fix $g,h\in U$ and a finite coefficient quotient of exponent $p^r$.
There is a subgroup $W$ of index $p^r$ in $U$ containing both elements.
Indeed at each step choose a nonzero character annihilating both and
pass to its kernel. The constant vector $\delta_W(g,h)$ projects to
zero modulo this coefficient quotient, giving zero for $\delta_U(g,h)$
there. All such finite quotients separate points, proving the claim.
\end{proof}

\begin{lemma}\label{small}
For procyclic $G$ every object for the completed regular module is split.
\end{lemma}
\begin{proof}
For finite $G$ with generator $x$ of order $m$, the norm
$A/(x-1)A\to A^x$ is bijective: it writes the sum of the entries
in each coordinate. For any point above $x$ its $m$-th power is fixed
by $x$. Thus choose $s_x$ with $P_m(s_x)=0$ in the identity fibre.
For infinite $G=\Z$ choose any $s_x$ above a topological generator $x$.

Here are details that make the choice compatible on all fibres, even
when the base is infinite. For each nontrivial $U_j=p^jG$, put
$y_j=p^j x$. In the actual extension $S(U_j)$ take the image of
$P_{p^j}(s_x)$ above $y_j$. This point generates a continuous splitting
of $U_j$: for a finite cyclic base it has the required order, and for
an infinite base any lift generates a section because the total group
is pro-$p$. The sections agree after projection from smaller subgroups,
by the power law on generators. Use the trivial section at the trivial
subgroup. Above a generator $g$ of $U_j$ the map $S_g\to S(U_j)_g$
is bijective since $D_{U_j}=(g-1)A$. Define $s_g$ there by this section,
and take the origin at zero. By compatibility its images realize the
sections in every open subgroup containing $g$.

Conjugation fixes $s_x$, hence also its positive powers, and thus
the entire sections by continuity and density in each $U_j$.
This fixes $s_g$ in the original fibre as well. The section is
continuous on each clopen generator stratum by compactness. At zero
in the infinite case, any cluster point as $g\to0$ maps to the
identity of every $S(U_j)$, hence is the origin since
$\bigcap_jD_{U_j}=0$. This proves continuity, also for nets.
For positive integers $n$ with $nx\ne0$ the definition gives
$s_{nx}=P_n(s_x)$ by the splitting of $U_{v_p(n)}$;
at $nx=0$ the order condition applies. Thus every power respects
the section by density and continuity. The subgroup laws already
split on it. The trivial group is immediate.
\end{proof}

If $d(G)\le1$, the group is procyclic: all finite quotients are cyclic,
and the conditions of projecting to a generator are simultaneously
soluble by compactness. Otherwise, in the absence of rank two we have
$d(G)\ge3$. Along a finite chain of index-$p$ steps to any open subgroup,
the kernel of each character restriction has dimension at most one.
Hence every open subgroup still has rank at least three. This proves
the first assertion of Theorem~\ref{main}.

\section{Changing a single central law}

Let $U$ be open with $d(U)=2$, and fix $0\ne a\in M[p]$.
Write $V=U/pU\simeq\F^2$ with basis $x,y$ and set $z=x+y$.
Indeed $pU$ is closed and the continuous characters separate points
of the elementary abelian profinite quotient. Define
\[
 u(iz)=i\quad(i\in\F),\qquad u(v)=0\quad(v\notin\F z),\qquad
 c(v,w)=u(v)+u(w)-u(v+w).
\]
The function $u$ is additive on every proper subspace but not globally.
For $G$ take the split coarse data and change only the law on $S(U)$,
adding
\[
 c(\bar g,\bar h)\,(a)_{G/U},\qquad g,h\in U,
\]
to the product, where bars denote images in $V$ and $(a)_{G/U}$
is the constant vector. This is a continuous coboundary. The law
remains commutative and the powers are unchanged. Every proper open
subgroup of $U$ maps to a proper subspace of $V$, since its nontrivial
finite quotient admits a nonzero character. The correction therefore
vanishes upon restriction to every smaller open subgroup. In every
strictly larger open subgroup $W$ it projects to zero because
$[W:U]a=0$. External conjugations preserve it. Thus all compatibility
requirements hold.

\begin{proposition}\label{bad}
The modified object cannot be realized.
\end{proposition}
\begin{proof}
Restrict to $U$ and project coefficients to the identity coset in the
finite decomposition of $\reg{M}{G}$ over $G/U$. This gives the
regular module $\reg{M}{U}$, then project further to $B=M[V]$.
The composite is a continuous $U$-equivariant surjection. On
$U$-coinvariants it takes the constant vector to $a$. These operations
preserve genuine realizability: divide the restricted extension by the
kernel of the coefficient projection, which amounts on each fibre and
subgroup law to the induced quotient. The resulting data are precisely
the inflation of the corresponding modified object over $V$ with
coefficient $B$. In fact every proper open subgroup of $U$ has proper
image in $V$, and only the full law has been changed.

If these inflated data are realized, the identity origins over $pU$
are a continuous normal splitting of $pU$ in the extension: here
$B$ acts trivially by conjugation on the preimage of $pU$, its
specified subgroup law is split, and conjugation preserves the origins.
The origin section is continuous by the compact identification with
the given data. Dividing by this closed normal splitting realizes the
object over $V$. To check the fibre assertion, on the preimage of the
line spanned by $\bar g$ the subgroup differences are exactly
$(g-1)B$. Thus the subgroup law identifies translation by the chosen
lifts of $pU$ with the identity identification of the inflated fibres.
The laws descend using the full preimages of subgroups of $V$.

Finally every genuine extension of $V$ by $B$ is split. For clarity,
choose normalized lifts with cocycle $f(v,w)\in M[V]$. In coordinates
the cocycle identity evaluated at $t$ on $(v,w,t-v-w)$ gives
\[
 f(v,w)_t=b(v)_t+b(w)_{t-v}-b(v+w)_t,\qquad
 b(v)_t=f(v,t-v)_t .
\]
This is the regular-module case of Shapiro's lemma. In a split extension
the orbit above $v$ with $\operatorname{ord}(v)$-th power equal to the
identity origin is unique: on each regular cyclic orbit the norm
identifies coinvariants with invariants. The modified data have the
same powers, so any isomorphism must preserve these origins. In the
full central quotient their product over $x,y$ is changed by $-a\ne0$.
This contradiction proves the proposition.
\end{proof}
This finishes Theorem~\ref{main}. Notice that $a$ need not remain
nonzero in $M/pM$. The argument does not reduce $M$ modulo $p$.

\section{Integral rigidity in dimension two}

It remains to treat $G=\Z^2$ with basis $x,y$ and $M[p]=0$.
In $S(G)$ the commutator $[X,Y]=XYX^{-1}Y^{-1}$ is a continuous
alternating bilinear function of the base elements, since this extension
is central. It is determined by one value $a\in M$ over $x,y$.

\begin{lemma}\label{actual}
Every such value occurs in the full central quotient of a genuine
extension by $A$.
\end{lemma}
\begin{proof}
This is a case of the profinite Magnus construction
\cite[Theorems 2--3]{R} and the classical rank-two free
metabelian pro-$p$ commutator module
(cf.\ \cite[Proposition 1.2(i)]{S}). We include the elementary
construction. Write $R=\reg{\Z}{G}$, and use multiplicative notation
for group elements inside $R$. In $R^2\rtimes G$ take the closed subgroup
$E$ generated by $X=(e_1,x)$ and $Y=(e_2,y)$. Their commutator is
$k=(1-y,x-1)$. Its closed normal span is $Rk$: the translates
generate densely over the integers and $Rk$ is compact.
Multiplication by $x-1$ is injective in $R$. Indeed an $x$-invariant
array at a finite level is constant on each $x$-orbit. Projecting
from $G/p^{j+r}G$ to $G/p^jG$ sums multiples of $p^r$ equal entries
along those orbits, hence is zero modulo $p^r$. This holds at all levels.
Thus $Rk$ is a copy of $R$. The quotient $E/Rk$ is abelian pro-$p$
on two generators mapping onto $G$ with the given basis images.
The continuous map back from $\Z^2$ on these generators is an inverse.
Consequently the kernel of $E\to G$ is exactly $Rk$.

Push out by the continuous $G$-map $Rk\to A$ taking $k$ to the point
mass of value $a$ at the identity, using $\Z\to M$, $1\mapsto a$,
on coefficients. Explicitly, quotient $A\rtimes E$ by the closed
normal antidiagonal copy of $Rk$. This works without surjectivity
of the coefficient map. Augmentation of the commutator is $a$.
\end{proof}

Subtract this genuine coarse object by Baer sum from the given data.
For this operation take the fibre product over the base and push out
the two torsor coefficients by subtraction; on each subgroup law it
is ordinary Baer difference. These are compact quotients, with the
induced continuous operations. Addition recovers the original object
up to isomorphism: in a difference of an object with itself, pairs
of identical points give canonical origins with all laws split.
We are thus reduced to proving splitting when $S(G)$ is abelian.

\begin{lemma}\label{origins}
In this reduced case each fibre has exactly one $G$-fixed point.
\end{lemma}
\begin{proof}
At zero use the identity origin. For $g\ne0$ set $Q=G/\cl{g}$.
By elementary divisors $Q\simeq\Z\times T$ with $T$ cyclic of finite
$p$-power order, possibly trivial. The affine action has coefficient
$\reg{M}{Q}$. Its crossed map $b$ has zero augmentation: on the image
in $S(G)$ conjugation is internal in an abelian group. This property
is unaffected by translating the chosen point.

First kill $b|_T$ by a translation: the module on $T$ is the finite
regular array with coefficient $\reg{M}{\Z}$, so the explicit crossed
map formula of Lemma~\ref{affine} applies. For a generator $t$ of the
$\Z$ factor, $b(t)$ is then $T$-invariant by commutation, hence is
$|T|$ identical copies of a vector $v\in\reg{M}{\Z}$. We have
$|T|\aug(v)=0$, so $\aug(v)=0$ by the hypothesis on $M$. The
augmentation kernel equals $(t-1)\reg{M}{\Z}$ by the orbit-sum
identity of Section 2. A $T$-invariant translation therefore kills
$b(t)$ as well. Continuity gives a fixed point. For all $g$, including
zero, $G/\cl{g}$ is infinite, so uniqueness follows from the
invariant-vector argument of Lemma~\ref{affine}.
\end{proof}

\begin{proof}[Conclusion of Theorem~\ref{free}]
Once again the fixed section is continuous and preserved by powers.
For $g,h\in U$ the images of the section in $S(U)$ commute by the internal conjugation
law and fixedness. Hence for every $n\ge1$,
\[
 p^n\delta_U(g,h)=\delta_U(p^ng,p^nh)
   =\operatorname{pr}_{p^nU,U}\delta_{p^nU}(p^ng,p^nh).
\]
The last defect is a constant vector and $[U:p^n U]=p^{2n}$.
Consequently each entry $b$ of $\delta_U(g,h)$ satisfies
$p^n b\in p^{2n}M$. Since $M[p]=0$, this implies $b\in p^nM$
for all $n$. Finite $p$-group quotients separate points, so $b=0$.
All subgroup laws split on the fixed section. Undoing the Baer
subtraction gives a genuine realization. When $a\ne0$ in
Lemma~\ref{actual} the full central quotient is nonabelian, so splitting
is not forced. For $d=0,1$ and $d\ge3$ splitting was proved in Section 3;
the negative direction for $d=2$ is Proposition~\ref{bad}.
\end{proof}

\section*{Research direction and use of generative AI}
An Ju set the research direction and selected the problem area.
OpenAI's ChatGPT and Codex tools were used extensively for literature
searches, formulation of the results, development of proofs,
drafting, and revision. The mathematical arguments and text were
generated primarily by AI. Separate AI-assisted checks are not
human peer review or formal proof verification.

\end{document}